\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[hmargin=1.1in,vmargin=1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\Cs}{C^*}

\title[Keeping every species in the neutral Moran model]{Keeping every species in the neutral Moran model\\ by changing few of the winners}
\author{Chris Ozols}
\date{December 30, 2026}

\begin{document}

\begin{abstract}
In a closed, well-mixed community of $N$ individuals and $S\ge2$ species, a uniformly random individual dies in each step, and a parent, drawn independently and uniformly before the death, passes its species to the replacement. In this neutral Moran model all species but one are eventually lost. We allow a rule that knows the whole past, the victim and the parent, but not the future, to give the place to any species that is present. The price of a step is the total variation distance between the law of the winning species and the fair lottery, given the past and the victim, and the cost of a rule is the upper limit of the expected average price over the first $T$ steps as $T\to\infty$. We show that every rule under which no species is ever lost has cost at least $(S-N/K)\big/\sum_{1\le j<K}\frac{(1-j/K)N^2}{j(N-j)}$ for every real $K$ with $1<K\le N$, and that the least cost is asymptotic to $(S-1)/(N\log(N/S))$ as $N/S\to\infty$, uniformly in $S$, with explicit bounds on both sides. The rule that acts only when the last individual of a species would be lost has the same asymptotic cost. We know the exact minimum for all $N$ only if $S=2$. We then study rules without memory that compare the victim with $k$ random survivors and can only give the place back to the victim's species. Let $S$ and $k\ge1$ be fixed, start with equally many individuals of each species, and let $N\to\infty$. If the probability of accepting the parent's species is nondecreasing in the number of sampled individuals of the victim's species, then the least cost tends to $(1-1/S)^{k+1}$. Without this condition and for $k=S+1$ it is asymptotic to $2(S-1)/N$, but the rule that shows this freezes the community in a state in which all species but one have a single individual. These bounds and limits have been proved formally in Lean~4. The question and the proofs were found by AI systems, as described in the paper.
\end{abstract}

\maketitle

\section{Introduction}

When a tree in a forest dies, other trees compete for its place. In the neutral theory of ecology~\cite{Hub01} this is a fair lottery: a species with a tenth of the trees wins with probability one tenth. In a closed community, chance alone then removes one species after another until a single one is left. Differences between species can prevent this, but only by changing the winner of some of the lotteries. We ask how small the share of changed winners can be if no species is ever to be lost. In a given model, a lower bound for this share holds for every mechanism, whatever its biology. If a very small share is enough, then a community in which almost every single replacement looks neutral can still owe all of its species to the few others. The closest earlier works that we know are by Horiguchi and Kobayashi~\cite{HK25}, who control two species against extinction at a cost such as the relative entropy, and by Constable and Kokko~\cite{CK18}, who study how many types are present in the long run if rare types have an advantage.

\subsection*{The model}
Let $2\le S\le N$. Each of $N$ places is occupied by one individual, which belongs to one of the species $1,\dots,S$. All species are present at time $0$. In each step $t=0,1,2,\dots$ a \emph{victim} and a \emph{parent} are drawn independently and uniformly from the $N$ individuals, both before the death, so they can coincide. In the neutral Moran model~\cite{Mor58} the victim is replaced by an individual of the parent's species.

A \emph{rule} may change this. It chooses the species of the replacement, the \emph{winner}, among the species present before the death. Its choice may be random, with probabilities that depend on the populations, victims, parents and winners of all earlier steps, on the current population, and on the current victim and parent. They do not depend on future draws. Let $n_i$ be the number of individuals of species $i$ before the step, and let $z_i=n_i/N$. Given the history (including the current population) and the victim, the parent has species $i$ with probability $z_i$, and the winner is $i$ with some probability $Q_i$. The \emph{price} of the step is the total variation distance
\[
d_t=\frac12\sum_{i=1}^S|Q_i-z_i| .
\]
This is the smallest probability, over all couplings, that the winner differs from the winner of a fair lottery. So every rule replaces the parent's species by another one with at least this probability. If a rule changes winners only to the victim's species, as all rules constructed below do, then the two are equal. Let
\[
C_T=\frac1T\sum_{t=0}^{T-1}\E d_t,\qquad C=\limsup_{T\to\infty}C_T .
\]
We call $C$ the \emph{cost} of the rule. A rule is \emph{safe} if with probability one no species is ever lost. Let $\Cs$ be the infimum of the costs of all safe rules. It could depend on the initial population, but all statements below hold for every initial population in which all species are present, unless we say otherwise.

The \emph{last-individual rule} lets the parent's species win, except when the victim is the last individual of its species. Then the victim's species wins. This rule is safe. Let $G$ be its cost.

\subsection*{Results}
For real $K$ with $1<K\le N$ and for real $L>1$ let
\[
D_K=\sum_{1\le j<K}\Bigl(1-\frac jK\Bigr)\frac{N^2}{j(N-j)}\qquad\text{and}\qquad\varrho(L)=\frac{L+\log L+1}{L-1},
\]
where $j$ runs over integers.

\begin{theorem}\label{thm:main}
Let $2\le S\le N$, and let all species be present at time $0$.
\begin{enumerate}
\item[(a)] For every safe rule, every real $K$ with $1<K\le N$ and every integer $T\ge1$,
\[
C_T\ge\frac{S-N/K}{D_K}-\frac NT .
\]
Hence $\liminf_{T\to\infty}C_T\ge(S-N/K)/D_K$ for every safe rule, and $\Cs\ge(S-N/K)/D_K$.
\item[(b)] If $L=\log(N/S)>1$ and $A=(S-1)/(NL)$, then $A/\varrho(L)\le\Cs\le G\le A$.
\item[(c)] As $N/S\to\infty$, the ratios $\Cs/A$, $G/A$ and $G/\Cs$ tend to $1$, uniformly in $S$ and in the initial population.
\end{enumerate}
\end{theorem}

So the least cost is asymptotic to $(S-1)/(N\log(N/S))$. For $K=N$ we have $D_N=NH_{N-1}$ with $H_m=1+\frac12+\dots+\frac1m$, and~(a) gives $\Cs\ge(S-1)/(NH_{N-1})$. Smaller $K$ are better if there are many species. The next proposition follows from known theorems, namely Ewens' sampling formula and Darroch's theorem on the mode of a sum of independent indicators. We write $c(n,s)$ for the unsigned Stirling numbers of the first kind.

\begin{proposition}\label{prop:last}
Let $2\le S\le N$.
\begin{enumerate}
\item[(a)] For the last-individual rule, $C_T$ converges as $T\to\infty$, and
\begin{equation}\label{eq:G}
G=\frac{N-1}N\cdot\frac{c(N-1,S-1)}{c(N,S)} .
\end{equation}
\item[(b)] If $S=2$, then $\Cs=G=1/(NH_{N-1})$.
\item[(c)] If $N\ge145\,S$, then $G<1/1000$.
\end{enumerate}
\end{proposition}

For example, let $N=10{,}000$. Then~\eqref{eq:G}, evaluated in exact integer arithmetic, gives $G\approx0.000988$ for $S=69$ and $G\approx0.001004$ for $S=70$, and Theorem~\ref{thm:main}(a) with $K=943$ gives $\Cs\ge0.001009$ for $S=76$, and hence for $S\ge76$. So $69$ species can be kept at a cost below $1/1000$, and $76$ cannot be kept by any rule at this cost. We do not know the answer for $70$ to $75$ species. For $S\ge3$ we have no proof that the last-individual rule is optimal.

The last-individual rule needs to know when a species is down to one individual. Our second theorem is about rules that see much less. Let $1\le k<N$. In each step, a \emph{$k$-sample rule} draws a uniformly random set of $k$ of the $N-1$ survivors, independently of the parent. (A surviving parent can be in the set.) Let $l$ be the number of its members that belong to the victim's species. If the parent has the victim's species, then this species wins. Otherwise the parent's species wins with probability $q_l$, and the victim's species wins with probability $1-q_l$. The numbers $q_0,\dots,q_k\in[0,1]$ do not change in time, but they may depend on $N$. We call the rule \emph{monotone} if $q_0\le q_1\le\dots\le q_k$. Then a species is protected less if more of its members are seen.

\begin{theorem}\label{thm:sample}
Let $S\ge2$ and $k\ge1$ be fixed, let $N=Sm$, start with $m$ individuals of each species, and let $m\to\infty$.
\begin{enumerate}
\item[(a)] The infimum of the costs of all safe monotone $k$-sample rules tends to $(1-1/S)^{k+1}$. The rule with $q_0=0$ and $q_1=\dots=q_k=1$ is safe, and its cost has the same limit.
\item[(b)] Let $k=S+1$. The infimum of the costs of all safe $k$-sample rules, multiplied by $N$, tends to $2(S-1)$. For $m\ge2$ the rule with $q_1=1$ and $q_l=0$ for $l\ne1$ is safe and has the cost $(S-1)(2N-S)/N^2$. With probability one, it reaches after a finite time a state in which one species has $N-S+1$ individuals and the others have one each, and from then on the numbers $n_i$ never change.
\end{enumerate}
\end{theorem}

So with a fixed view, a monotone rule has to change a positive fraction of the winners, however large the community is. The rule in~(b) is much cheaper, but it lets the community freeze with one species in all places but $S-1$. In this state a victim from a small species sees no relative, a victim from the large species sees at least two, and no replacement that would change the community is accepted anymore. A small cost and the survival of all species therefore do not imply that the community is diverse.

To a lesser degree this is also true for the last-individual rule. In the long run it visits a state $(n_1,\dots,n_S)$ with frequency proportional to $\prod_i1/n_i$. This is Ewens' distribution conditioned on $S$ species, so the abundances are as uneven as in a neutral model with the same number of species (Section~\ref{sec:last}). For $N=10{,}000$ and $S=69$, on average about $10$ of the species have only one individual. For $S=2$ and large $N$, the smaller species has at most $\sqrt N$ individuals about half of the time.

\subsection*{Limits of the result}
The community is closed and well mixed, one individual is replaced at a time, and the fair lottery is uniform. Spatial dispersal, unequal parents and arriving species are not covered, and we draw no conclusion about real forests. Costs are long-run averages for fixed $N$, and limits in $N$ are taken afterwards. We give no bound for the time until the community in Theorem~\ref{thm:sample}(b) is frozen. The proofs use that the victim and the parent are independent of the past, so a rule that knows future draws is not covered. The last-individual rule must also be able to supply the species that would be lost. The convergence in Theorem~\ref{thm:main}(c) is slow: for $N/S=145$ we have $\varrho(L)\approx1.91$. The balanced initial population matters in Theorem~\ref{thm:sample}(a): the rule with $q_0=\dots=q_k=0$ is monotone and freezes every initial population, and this is cheap if one species already has almost all places.

\subsection*{Related work}
Horiguchi and Kobayashi~\cite{HK25} treat the coexistence of two species in the Moran model as a problem of stochastic control. They maximize the expected time to the loss of a species minus a control cost, which is a relative entropy or another strictly convex function of the changed rates. From numerical results they expect that in the limit of large populations the optimal control acts only at the boundary \cite[Appendix~G]{HK25}, as the last-individual rule does. Bonneuil~\cite{Bon22} maximizes the expected time of coexistence of two alleles in a Moran model by controlling mortality and population growth.

Constable and Kokko~\cite{CK18} study how many mating types a population keeps if its members reproduce sexually with propensity $1-c$, which favors rare types, and otherwise asexually. From the population size, the mutation rate and $c$ they derive approximate bounds for the most likely stationary number of types. Without mutation and differences in mortality, type $i$ replaces type $j$ in their model at a rate proportional to $z_iz_j(1-\gamma z_i)$ with $\gamma=(1-c)/(1+c)$ \cite[(1)]{CK18}. For two types this is, up to a constant change of speed, a monotone $1$-sample rule with $q_0>0$. Such a rule is not safe, and in their model lost types are made up for by mutation. For more than two types and $c<1$ their rule differs from ours, since its factor depends on the frequency of the winner and not on that of the victim.

Kang, Mallmann-Trenn and Rivera~\cite{KMR21} call a protocol for interacting agents sustainable if no color ever vanishes. In their protocol an agent can give up its color only after it has met another agent of the same color, which is similar to the condition $q_0=0$. They show that the colors approach prescribed proportions. They do not count changes. Condit, Chisholm and Hubbell~\cite{CCH12} compute the rate at which species must arrive to maintain a given number of species in a neutral community, and compare it with data from a forest in Panama. There the lost species are replaced by others, whereas we keep the original ones. Ewens' formula~\cite{Ewe72} describes the abundances in the well-mixed neutral model in which new types arise by mutation. We use it in the form given by Tavar\'e~\cite{Tav21}.

For $S=2$, the number $NH_{N-1}$ is the mean time until the descendants of one individual have died out or taken over a neutral community \cite[Section~III.A]{ATN17}, and Proposition~\ref{prop:last}(b) follows from this in a few lines. The method for the lower bounds is standard: we use a function of the state that falls at a known mean rate under the fair lottery and that one changed winner can raise only by a bounded amount.

\section{The lower bound and the asymptotic formula}\label{sec:lower}

\begin{lemma}\label{lem:score}
Let $\beta_1\ge\beta_2\ge\dots\ge\beta_N\ge0$, let $f(n)=\beta_1+\dots+\beta_n$, and let $F=\sum_if(n_i)$ be the \emph{score} of a population. Then $0\le F\le N\beta_1$. In a state in which all species are present, the following holds.
\begin{enumerate}
\item[(i)] Under the fair lottery, the mean change of $F$ in one step is $-\sum_i\frac{n_i(N-n_i)}{N^2}(\beta_{n_i}-\beta_{n_i+1})$.
\item[(ii)] For every rule, the mean change of $F$ given the history is at most the number in {\rm(i)} plus $\beta_1$ times the mean of $d_t$ given the history.
\end{enumerate}
\end{lemma}

\begin{proof}
The bounds for $F$ are clear, since $\sum_in_i=N$. As $S\ge2$, all $n_i$ are at most $N-1$. Under the fair lottery, $n_i$ increases by $1$ if the parent belongs to species $i$ and the victim does not, and it decreases by $1$ in the opposite case. Both have probability $n_i(N-n_i)/N^2$. Since $f(n+1)-f(n)=\beta_{n+1}$ and $f(n-1)-f(n)=-\beta_n$, this proves~(i).

For~(ii) we fix the history and the victim. Let $n_i^-$ be the numbers of individuals after the death. If species $j$ wins, the score becomes $\sum_if(n_i^-)+\beta_{n_j^-+1}$. So the mean scores under the rule and under the fair lottery differ by
\[
\sum_{j=1}^S(Q_j-z_j)\,\beta_{n_j^-+1}\le\beta_1\sum_{j=1}^S\max(0,Q_j-z_j)=\beta_1d_t .
\]
It remains to average over the victim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}{\rm(a)}]
Let $c_j=\max(0,1-\frac jK)\frac{N^2}{j(N-j)}$ for $1\le j\le N-1$, and let $\beta_a=\sum_{j=a}^{N-1}c_j$ for $1\le a\le N$. Then $\beta_N=0$ and $\beta_1=D_K>0$, because $c_1>0$. By Lemma~\ref{lem:score}(i), the mean change of $F$ under the fair lottery is
\[
-\sum_{i=1}^S\max\Bigl(0,1-\frac{n_i}K\Bigr)\le-\sum_{i=1}^S\Bigl(1-\frac{n_i}K\Bigr)=-\Bigl(S-\frac NK\Bigr)
\]
as long as all species are present. Under a safe rule this is always the case. Let $F_t$ be the score at time $t$. By Lemma~\ref{lem:score}(ii), $\E F_{t+1}-\E F_t\le-(S-N/K)+D_K\,\E d_t$. We sum over $t<T$ and use $0\le F_t\le ND_K$:
\[
-ND_K\le\E F_T-F_0\le-T\Bigl(S-\frac NK\Bigr)+D_K\,T\,C_T .
\]
Division by $D_KT$ gives the claim. For $T\to\infty$ it gives the bounds for $\liminf C_T$ and $\Cs$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}{\rm(b)}]
Since the last-individual rule is safe, $\Cs\le G$.

\emph{The upper bound for $G$.} We use Lemma~\ref{lem:score} with $\beta_a=\sum_{j=a}^{N-1}1/j$. Under the fair lottery, the mean change of $F$ is $-\sum_i(N-n_i)/N^2=-(S-1)/N$. The last-individual rule differs from the fair lottery only if the victim is the last individual of a species $i$ and the parent belongs to another species $j$. If $n_j=b$, the change of the winner from $j$ to $i$ raises the resulting score by $\beta_1-\beta_{b+1}=H_b\ge\log b$. Fix the history and a victim that is the last individual of its species, and let $b_1,\dots,b_{S-1}$ be the numbers of individuals of the other species. Their sum is $N-1$. If the parent belongs to another species, then it is uniformly distributed on these $N-1$ individuals. So in this case the mean gain is at least
\[
\sum_{j=1}^{S-1}\frac{b_j}{N-1}\log b_j\ge\log\frac{N-1}{S-1}\ge\log\frac NS=L .
\]
Here the first inequality is Jensen's inequality for the convex function $x\log x$, and the second one holds because $S(N-1)\ge N(S-1)$. The probability of a change, given the history and the victim, is $d_t$. Hence $\E F_{t+1}-\E F_t\ge-\frac{S-1}N+L\,\E d_t$. Since $0\le F_t\le NH_{N-1}$, summation over $t<T$ gives $L\,C_T\le\frac{S-1}N+\frac{NH_{N-1}}T$, and $G\le A$ follows for $T\to\infty$.

\emph{The lower bound for $\Cs$.} We use~(a) with $K=\min(N,NL/S)$. This is allowed, since $N/S>1$ and $L>1$. If $K=N$, then $S-N/K=S-1$. Otherwise $S-N/K=S(1-1/L)$. In both cases $S-N/K\ge(S-1)(1-1/L)>0$. Since $K\le N$, we have $1-j/K\le1-j/N$. So every term of $D_K$ is at most $N/j$. If $J\ge1$ is the largest integer less than $K$, then
\[
D_K\le NH_J\le N(1+\log J)\le N\Bigl(1+\log\frac{NL}S\Bigr)=N(1+L+\log L) .
\]
Hence $\Cs\ge(S-1)(1-1/L)/\bigl(N(1+L+\log L)\bigr)=A/\varrho(L)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}{\rm(c)}]
By~(b), the ratios $\Cs/A$ and $G/A$ lie between $1/\varrho(L)$ and $1$, and $G/\Cs$ lies between $1$ and $\varrho(L)$. Moreover $\varrho(L)=1+(\log L+2)/(L-1)\to1$ as $L\to\infty$, and $L$ depends only on $N/S$.
\end{proof}

\section{The last-individual rule}\label{sec:last}

\begin{proof}[Proof of Proposition~\ref{prop:last}{\rm(a)}]
Under the last-individual rule, $(n_1,\dots,n_S)$ is a Markov chain on the set $\mathcal E$ of all vectors of positive integers with sum $N$. For $i\ne j$ and $n_i\ge2$, one individual passes from species $i$ to species $j$ with probability $n_in_j/N^2$, and there are no other changes. The chain is irreducible, because every vector in $\mathcal E$ can be turned into any other one by moving individuals one at a time from a species that has too many to one that has too few. The numbers
\[
\pi(n)=\frac1{Z(N,S)}\prod_{i=1}^S\frac1{n_i},\qquad Z(N,S)=\sum_{n\in\mathcal E}\prod_{i=1}^S\frac1{n_i},
\]
form its stationary distribution. Indeed, let $n'$ arise from $n$ by a passage from $i$ to $j$. The passage back has probability $(n_j+1)(n_i-1)/N^2$, and $\pi(n)\,n_in_j=\pi(n')\,(n_i-1)(n_j+1)$.

In the state $n$, the mean of the price over the victim is $\frac1N(1-\frac1N)$ times the number of species with one individual. By the ergodic theorem for finite Markov chains and by symmetry,
\begin{equation}\label{eq:single}
C_T\to\frac{N-1}{N^2}\,S\,\pi(n_1=1)=\frac{N-1}{N^2}\,S\,\frac{Z(N-1,S-1)}{Z(N,S)} .
\end{equation}
From $\sum_nZ(n,s)x^n=(-\log(1-x))^s=s!\sum_nc(n,s)x^n/n!$ we get $Z(n,s)=s!\,c(n,s)/n!$. So the last quotient is $\frac NS\cdot\frac{c(N-1,S-1)}{c(N,S)}$, and~\eqref{eq:G} follows.
\end{proof}

If $a_j$ is the number of species with $j$ individuals, then the $S!/\prod_ja_j!$ ways to label the species give $(a_1,\dots,a_N)$ a stationary probability proportional to $\prod_j1/(j^{a_j}a_j!)$. This is Ewens' sampling formula conditioned on $S$ species~\cite[(5)]{Tav21}. By~\eqref{eq:single}, the stationary mean number of species with one individual is $N^2G/(N-1)$. For $N=10{,}000$ and $S=69$ this is about $9.9$. For $S=2$ the stationary probability of $n_1=n$ is proportional to $\frac1{n(N-n)}$. The sum of these numbers is $2H_{N-1}/N$, and the sum over $n\le\sqrt N$ is asymptotic to $\frac{\log N}{2N}$. So the smaller species has at most $\sqrt N$ individuals with a probability that tends to $\frac12$ as $N\to\infty$.

\begin{proof}[Proof of Proposition~\ref{prop:last}{\rm(b)}]
We have $c(N,2)=(N-1)!\,H_{N-1}$ and $c(N-1,1)=(N-2)!$. So~\eqref{eq:G} gives $G=1/(NH_{N-1})$, and this is the lower bound for $\Cs$ in Theorem~\ref{thm:main}(a) with $K=N$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:last}{\rm(c)}]
Let $\theta=N/1000$, and let $X$ be the sum of independent random variables $\xi_0,\dots,\xi_{N-2}$ with values in $\{0,1\}$ and $\P(\xi_i=1)=\theta/(\theta+i)$. By~\cite[(2)--(4)]{Tav21},
\[
\P(X=s)=\frac{\theta^s\,c(N-1,s)}{\theta(\theta+1)\cdots(\theta+N-2)}\qquad(1\le s\le N-1).
\]
We have $N\ge145\,S\ge290$, so $1000/N<4$. Since $\theta/(\theta+x)$ is decreasing in $x$,
\[
\E X\ge\int_0^{N-1}\frac{\theta\,dx}{\theta+x}=\theta\log\Bigl(1001-\frac{1000}N\Bigr)>\frac N{1000}\log997>\frac N{145}\ge S,
\]
because $\log997>6.9>1000/145$. By Darroch's theorem~\cite[Theorem~4]{Dar64} (see also \cite[(2.2)]{TT23}), the distribution of $X$ is unimodal, and its modes are among the two integers next to $\E X$, or equal to $\E X$ if this is an integer. So no mode is less than $S$, and $\P(X=S-1)\le\P(X=S)$. This means that $c(N-1,S-1)\le\theta\,c(N-1,S)$. With $c(N,S)=c(N-1,S-1)+(N-1)\,c(N-1,S)$ we get
\[
G\le\frac{N-1}N\cdot\frac\theta{\theta+N-1}<\frac\theta N=\frac1{1000} .\qedhere
\]
\end{proof}

\section{Monotone sample rules}\label{sec:mono}

We now consider $k$-sample rules. If the victim's species has $a$ individuals and the parent has another species, then the parent's species wins with probability
\[
w(a)=\sum_{l=0}^kq_l\binom{a-1}l\binom{N-a}{k-l}\Big/\binom{N-1}k .
\]
So $(n_1,\dots,n_S)$ is a Markov chain in which one individual passes from species $i$ to species $j\ne i$ with probability $z_iz_jw(n_i)$. The mean of the price over the victim is
\begin{equation}\label{eq:price}
g(n)=\sum_{i=1}^Sz_i(1-z_i)(1-w(n_i)) .
\end{equation}
The probability that the sample contains no member of the victim's species is
\begin{equation}\label{eq:zeta}
\zeta(a)=\binom{N-a}k\Big/\binom{N-1}k=\prod_{j=0}^{k-1}\frac{N-a-j}{N-1-j} .
\end{equation}

\begin{lemma}\label{lem:safe}
If $q_0=0$, then the rule is safe. Conversely, if $N=Sm$ with $m\ge k$ and the initial population has $m$ individuals of each species, then every safe $k$-sample rule has $q_0=0$.
\end{lemma}

\begin{proof}
If $q_0=0$, then $w(1)=0$, because the last individual of a species sees no relative. So no species is lost. Now let $q_0>0$. For $1\le a\le m$ we have $N-a\ge(S-1)m\ge k$, so $w(a)\ge q_0\zeta(a)>0$. Hence with positive probability species~$1$ loses an individual to species~$2$ in each of the steps $0,\dots,m-1$, and then it is lost.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sample}{\rm(a)}]
Consider a safe monotone $k$-sample rule, with $m\ge k$. By Lemma~\ref{lem:safe}, $q_0=0$. If $q_k=0$, then nothing is accepted, the community stays balanced, and the cost is $1-\frac1S\ge(1-\frac1S)^{k+1}$. So let $q_k>0$. We show that the community is close to balance most of the time, uniformly in the rule.

Fix $\eps$ with $0<\eps<1/(4S)$, and let $\delta=(\eps/4)^k$ and $r=1-\delta/(4S)$. Let $N$ be so large that $N\ge4k/\eps$ and $r^{\eps N/2}\le1/(2N)$. These conditions do not depend on the rule.

\emph{Step 1: The function $w$.} Let $a<b$. We compare victims whose species have $a$ and $b$ individuals, with the same sample. Let $M\subset M'$ be sets of $a-1$ and $b-1$ survivors. A sample contains at least as many members of $M'$ as of $M$. So $w(a)\le w(b)$. If the sample is contained in $M'\setminus M$, then these numbers are $k$ and $0$. If $b-a\ge\eps N/2$, this has the probability
\[
\prod_{j=0}^{k-1}\frac{b-a-j}{N-1-j}\ge\Bigl(\frac\eps2-\frac kN\Bigr)^k\ge\delta .
\]
Hence
\begin{equation}\label{eq:wgap}
w(b)-w(a)\ge\delta q_k\quad\text{if }b-a\ge\eps N/2,\qquad\text{and}\qquad w\le q_k .
\end{equation}

\emph{Step 2: An exponential score.} Let $F(n)=\sum_i(r+r^2+\dots+r^{n_i})$. Then $0\le F\le S/(1-r)$. A passage from $i$ to $j$ changes $F$ by $r^{n_j+1}-r^{n_i}=(r^{n_j}-r^{n_i})-(1-r)r^{n_j}$. So the mean change of $F$ in the state $n$ is
\begin{equation}\label{eq:drift}
\Delta(n)=\sum_{i<j}z_iz_j\bigl(w(n_i)-w(n_j)\bigr)\bigl(r^{n_j}-r^{n_i}\bigr)-(1-r)\sum_{i\ne j}z_iz_jw(n_i)\,r^{n_j},
\end{equation}
where we have combined the terms for $(i,j)$ and $(j,i)$ in the first sum. All terms of the first sum are nonnegative, because $w$ is nondecreasing and $r<1$. The second sum is at most $q_k\sum_jz_jr^{n_j}$.

Let $a$ be the smallest and $b$ the largest of the numbers $n_i$. Since $\sum_jz_jr^{n_j}\le r^a$, we have
\begin{equation}\label{eq:anystate}
\Delta(n)\ge-(1-r)q_k\,r^a
\end{equation}
in every state. Now suppose that $a\le\frac NS-\eps N$. Since $b\ge\frac NS$, we have $b-a\ge\eps N$. Let $h$ be a species with $n_h=b$. Then $z_h\ge\frac1S$. Let $I$ be the set of all $j$ with $n_j\le b-\eps N/2$. For $j\in I$ we have $r^b\le r^{\eps N/2}r^{n_j}\le\frac12r^{n_j}$. So by~\eqref{eq:wgap}, the pair $\{h,j\}$ contributes at least
\[
\frac{z_j}S\,\delta q_k\cdot\tfrac12r^{n_j}=2(1-r)q_k\,z_jr^{n_j}
\]
to the first sum in~\eqref{eq:drift}. For $j\notin I$ we have $n_j>b-\eps N/2\ge a+\eps N/2$, so $\sum_{j\notin I}z_jr^{n_j}\le r^{a+\eps N/2}\le r^a/(2N)$. The set $I$ contains a species with $a\ge1$ individuals, so $\sum_{j\in I}z_jr^{n_j}\ge r^a/N$. Together,
\begin{equation}\label{eq:lowstate}
\Delta(n)\ge(1-r)q_k\Bigl(\sum_{j\in I}z_jr^{n_j}-\frac{r^a}{2N}\Bigr)\ge\frac{(1-r)q_k}{2N}\,r^a\qquad\text{if }a\le\frac NS-\eps N .
\end{equation}

\emph{Step 3: Low states are rare.} Let $p_T$ be the expected fraction of the times $t<T$ at which $a\le\frac NS-2\eps N$. At these times we use~\eqref{eq:lowstate}. If $\frac NS-2\eps N<a\le\frac NS-\eps N$, then $\Delta\ge0$ by~\eqref{eq:lowstate}, and if $a>\frac NS-\eps N$, we use~\eqref{eq:anystate}. Summing the mean changes of $F$ over $t<T$, we get
\[
\frac S{1-r}\ge T(1-r)q_k\Bigl(\frac{p_T}{2N}\,r^{N/S-2\eps N}-r^{N/S-\eps N}\Bigr) .
\]
We divide by $T$ and let $T\to\infty$. Since $q_k>0$, this gives $\limsup_{T\to\infty}p_T\le2N\,r^{\eps N}\le1/(2N)$.

\emph{Step 4: The price.} Consider a state with $a>\frac NS-2\eps N$. Then all $z_i$ are greater than $\frac1S-2\eps$, and since their sum is $1$, they differ from $\frac1S$ by at most $2S\eps$. The factors in~\eqref{eq:zeta} satisfy
\[
\Bigl|\frac{N-a'-j}{N-1-j}-\Bigl(1-\frac{a'}N\Bigr)\Bigr|=\frac{|N-a'(1+j)|}{N(N-1-j)}\le\frac k{N-k}\qquad(1\le a'\le N,\ 0\le j<k).
\]
So $(1-z_i)\zeta(n_i)$ is a product of $k+1$ numbers in $[0,1]$ that differ from $1-\frac1S$ by at most $2S\eps+\frac k{N-k}$. Hence
\[
\Bigl|\sum_{i=1}^Sz_i(1-z_i)\zeta(n_i)-P\Bigr|\le\eta_N:=(k+1)\Bigl(2S\eps+\frac k{N-k}\Bigr),\qquad P:=\Bigl(1-\frac1S\Bigr)^{k+1} .
\]
As $q_0=0$, we have $1-w(n_i)\ge\zeta(n_i)$, with equality if $q_1=\dots=q_k=1$. By~\eqref{eq:price}, $g\ge P-\eta_N$ in the states considered here, and for the rule with $q_1=\dots=q_k=1$ we also have $g\le P+\eta_N$. In all other states $0\le g\le1$. With Step~3, every safe monotone rule with $q_k>0$ has a cost of at least $P-\eta_N-\frac1{2N}$, and the rule with $q_1=\dots=q_k=1$ has a cost of at most $P+\eta_N+\frac1{2N}$. We let $N\to\infty$ and then $\eps\to0$.
\end{proof}

\section{Sample rules without monotonicity}\label{sec:nonmono}

\begin{proof}[Proof of Theorem~\ref{thm:sample}{\rm(b)}: the rule that accepts for $l=1$]
Let $k=S+1$ and $m\ge2$, so that $k\le N-1$. The rule is safe by Lemma~\ref{lem:safe}. We have $w(a)=(a-1)\binom{N-a}S/\binom{N-1}{S+1}$. As long as all species are present, $1\le a\le N-S+1$, and $w(a)=0$ holds only for $a=1$ and $a=N-S+1$. If one species has $N-S+1$ individuals, then the others have one each, and no passage is possible anymore. In any other state let $h$ be a species with the largest number $b$ of individuals. Then $b\le N-S$, so some species $j\ne h$ has $n_j\ge2$. Since $b\ge2$ and the other $S-2$ species are present, $n_j\le N-S$. So $w(n_j)>0$, and a passage from $j$ to $h$ has positive probability. After fewer than $N$ passages of this kind one species has $N-S+1$ individuals. Since the state space is finite, such a state is reached after a finite time with probability one. From then on, $w(n_i)=0$ for all $i$, and by~\eqref{eq:price} the mean price is
\[
\sum_{i=1}^Sz_i(1-z_i)=1-\frac{(N-S+1)^2+S-1}{N^2}=\frac{(S-1)(2N-S)}{N^2} .
\]
Since prices are bounded, this is the cost of the rule, and $N$ times it tends to $2(S-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sample}{\rm(b)}: the lower bound]
We show that for every fixed $k\ge1$ the infimum of the costs of all safe $k$-sample rules, multiplied by $N$, has a limit inferior of at least $2(S-1)$. Consider such a rule, with $m\ge k$. By Lemma~\ref{lem:safe}, $q_0=0$, and so $1-w(a)\ge\zeta(a)$.

\emph{A quadratic score.} Let $R(n)=\frac12\sum_in_i^2$. A passage from $i$ to $j$ changes $R$ by $1+n_j-n_i$. For $i\ne j$ let $e_{ij}=z_iz_j(1-w(n_i))$, so that $g=\sum_{i\ne j}e_{ij}$, and put
\[
V=\sum_{i\ne j}z_iz_j=1-\sum_iz_i^2,\qquad U=\sum_{i\ne j}e_{ij}\,(N+n_j-n_i)\ge0 .
\]
Since $\sum_{i\ne j}z_iz_j(n_j-n_i)=0$, the mean change of $R$ in the state $n$ is
\[
\sum_{i\ne j}(z_iz_j-e_{ij})(1+n_j-n_i)=V-\bigl(U-(N-1)g\bigr) .
\]
Let $\langle\cdot\rangle_T$ be the expected average over the times $t<T$. We sum over $t<T$ and use $R\ge0$:
\begin{equation}\label{eq:quad}
(N-1)\,C_T\ge\langle U-V\rangle_T-\frac{R(n(0))}T .
\end{equation}

\emph{Two kinds of states.} Fix $\eta$ with $0<\eta<\frac14$, and let $N\ge2k/\eta$. Let $h$ be a species with the largest number of individuals. Then $z_h\ge\frac1S$.

If $z_h\le1-\eta$, then every factor of $\zeta(n_h)$ in~\eqref{eq:zeta} is at least $\eta-\frac kN\ge\frac\eta2$. So $g\ge z_h(1-z_h)\zeta(n_h)\ge\kappa:=\frac\eta S(\frac\eta2)^k$. In these states we also use that $U-V\ge-1$.

If $z_h>1-\eta$, then $V\le1-z_h^2\le2\eta$. For each of the other $S-1$ species $i$ we have $\frac1N\le z_i\le\eta$. So every factor of $\zeta(n_i)$ is at least $1-\eta-\frac kN\ge1-2\eta$, and $N+n_h-n_i\ge2(1-\eta)N$. Hence
\[
U\ge\sum_{i\ne h}z_iz_h\,\zeta(n_i)\,(N+n_h-n_i)\ge M_\eta:=2(S-1)(1-\eta)^2(1-2\eta)^k .
\]

\emph{Conclusion.} Let $p_T$ be the expected fraction of the times $t<T$ at which $z_h\le1-\eta$. Then $p_T\le C_T/\kappa$. Let $\eta$ be so small that $M_\eta>2\eta$. By~\eqref{eq:quad},
\[
(N-1)\,C_T\ge(1-p_T)(M_\eta-2\eta)-p_T-\frac{R(n(0))}T\ge M_\eta-2\eta-\frac{M_\eta+1}\kappa\,C_T-\frac{R(n(0))}T .
\]
For $T\to\infty$ we see that every safe $k$-sample rule has a cost of at least $(M_\eta-2\eta)/(N-1+(M_\eta+1)/\kappa)$. Since $M_\eta$ and $\kappa$ do not depend on $N$, the limit inferior in question is at least $M_\eta-2\eta$. This tends to $2(S-1)$ as $\eta\to0$.
\end{proof}

A rule with a larger sample can ignore all but $S+1$ of its members. So the infimum in Theorem~\ref{thm:sample}(b), multiplied by $N$, has the same limit for every fixed $k\ge S+1$.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
Theorems~\ref{thm:main} and~\ref{thm:sample} and Proposition~\ref{prop:last}(a) and~(c) have been proved formally in Lean~4 (version 4.35.0) with Mathlib, up to the differences listed below. The proofs use no axioms besides \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. There are nine theorems. Theorem~\ref{thm:main}(a) is \texttt{finite\_lower} (for finite $T$) and \texttt{long\_lower} (for $\liminf C_T$ and $\Cs$), and parts~(b) and~(c) are \texttt{comparison} and \texttt{uniform\_limit}. Proposition~\ref{prop:last}(a), with the safety of the last-individual rule, is \texttt{guard\_exact}, and (c) is \texttt{one\_in\_thousand}. The theorem \texttt{sample\_protection} is the first statement of Lemma~\ref{lem:safe}, and \texttt{fixed\_sample} is Theorem~\ref{thm:sample}(a). The theorem \texttt{unrestricted\_sample} contains the two limits in Theorem~\ref{thm:sample}(b), for the infimum and for the rule that accepts for $l=1$.

The formal statements differ from the text in two ways. A rule is called safe if at each time $t$ all species are present with probability one, which is equivalent to our definition. A sample is not drawn explicitly, but enters through the probabilities $w(a)$. The following have not been formalized: Proposition~\ref{prop:last}(b) as a separate statement, the interpretation of $d_t$ by couplings, the stationary distribution of $(n_1,\dots,n_S)$ and its relation to Ewens' formula (only stationarity on the level of labeled places is proved), the numbers for $N=10{,}000$, the exact cost and the freezing of the community in Theorem~\ref{thm:sample}(b), the second statement of Lemma~\ref{lem:safe} for $m=k$, and the remark on larger samples. The formal proof also differs from the one given here. For Proposition~\ref{prop:last}(c) it does not cite Darroch's theorem but proves the inequality that we need directly. For Theorem~\ref{thm:sample}(a) its score is $-N\sum_iH_{n_i-1}$ instead of the exponential score in Section~\ref{sec:mono}. For the rule in Theorem~\ref{thm:sample}(b) it treats the frozen states separately and bounds the cost with an exponential score, without a proof that such a state is reached with probability one.

The files are available at \url{https://github.com/cozuya/coldharvest-lean-proofs}. This paper refers to \href{https://github.com/cozuya/coldharvest-lean-proofs/tree/c848c881ac2bb8dda2e59ce08c28bbfae932ddd6}{commit \texttt{c848c881ac2b}}.

\subsection*{Use of AI}
The question, the theorems and the proofs were produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) was asked for important open questions in ecology. It posed the question how rarely species differences can change who replaces whom while a community still keeps its species, and it answered it for $S=2$.
\item In separate sessions, GPT-6.3 Astra and Claude Opus 5.6 (Anthropic) worked on the question and then checked each other's results. Both found the lower bound in Theorem~\ref{thm:main}(a) and the formula~\eqref{eq:G}. Claude Opus 5.6 found the relation to Ewens' formula and suggested the number $145$ from computations, and GPT-6.3 Astra proved that it is sufficient. GPT-6.3 Astra proved that the cost of the last-individual rule is asymptotic to the least cost, and it found Theorem~\ref{thm:sample}, including the rule that freezes the community.
\item Both models searched for earlier work. GPT-6.3 Astra wrote the formal statement and a detailed proof for it. In separate sessions, both models compared the statement with the claims. Claude Opus 5.6 wrote the Lean proof.
\item Claude Opus 5.6 wrote the text of this paper, with a different proof of Theorem~\ref{thm:sample}(a), and GPT-6.3 Astra checked the drafts.
\end{itemize}
The author directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
We found no earlier statement of Theorem~\ref{thm:main} or Theorem~\ref{thm:sample} in searches through December 30, 2026, but those searches were not exhaustive. We know \cite{Bon22} only from its abstract, and it may contain related results for two types. We could not open the papers of Trajstman~\cite{Tra74} and Kelly~\cite{Kel77} on stationary distributions of neutral models, which may contain the stationary distribution in Section~\ref{sec:last}. We know \cite{Dar64} from its abstract and from~\cite{TT23}, and \cite{Ewe72}, \cite{Hub01} and~\cite{Mor58} only from later descriptions. We would be glad to hear of any work that we missed.

\end{document}